\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[textwidth=157mm,textheight=238mm,top=29mm,
            headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}

\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{enumitem,booktabs,caption,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec}
\definecolor{ink}{HTML}{153F54}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A33A27}
\definecolor{slate}{HTML}{485761}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            pdfdisplaydoctitle=true,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Online Flow Time with Finite Lists of Processing Times},
  pdfauthor={AI-generated research manuscript},
  pdfsubject={AI research candidate. Competitive ratios in terms of list size and span for single-machine preemptive scheduling.},
  pdfkeywords={online flow time minimization, processing-time lists, list size, multiplicative span, gradually revealed jobs, competitive analysis}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15 \fi
\input{glyphtounicode}
\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{3pt}
\setlist{leftmargin=1.75em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\CR}{\mathrm{CR}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lists}{\mathcal{S}}
\newcommand{\rand}{\mathrm{rand}}
\newcommand{\detm}{\mathrm{det}}

\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Online Flow Time with Finite Lists\\[3pt]
of Processing Times\par}
\vspace{10pt}
{\large AI-generated research manuscript\par}
\vspace{3pt}
{\small AI research candidate \enspace$\cdot$\enspace Version 1
 \enspace$\cdot$\enspace 23 December 2026\par}
\end{center}
\begin{abstract}
In online flow time minimization on one preemptive machine, suppose
each job announces at most \(m\) possible processing times at release.
The largest entry of each list is at most \(\mu\) times its smallest.
We prove that the optimal competitive ratio is
\(\Theta(\min\{m,\mu\})\) for both deterministic and randomized
policies. One deterministic rule achieves the upper bound without
knowing either parameter. The lower bound holds on fixed inputs even
if one common list and all release times are announced in advance.

The rule reads the successive gaps between candidates, starting at
zero. With operations revealed one at a time, it is
\(24(1+m)\)-competitive even without a size estimate or advance
knowledge of \(m\). This answers the linear-bound question of
Lindermayr et al.\ (ESA 2026) in their unit-slot model. A certified
lower estimate within a factor \(\mu\) restores the joint guarantee.
\end{abstract}

\section{List size and span}\label{sec:intro}

A processing-time estimate may leave a long interval of possible
sizes. A list can exclude most of that interval. For example, a job
with list \(\{1,10,100\}\) that survives its first unit must need at
least nine more units. A scheduler can use this information
immediately. How much does it save in the worst case?

At its release time \(r_j\ge0\), job \(j\) gives a list
\(S_j=\{a_{j,1},\ldots,a_{j,m_j}\}\) of strictly increasing positive
numbers. Its true processing time \(p_j\) is one of them. Let
\(\mathcal L(m,\mu)\) contain all finite nonempty instances satisfying
\[
 m_j\le m
 \quad\text{and}\quad
 \frac{a_{j,m_j}}{a_{j,1}}\le\mu
 \qquad\text{for every job }j.
\]
Lists, scales and release times can differ arbitrarily across jobs.
The machine and its clairvoyant benchmark both have unit speed and
allow free preemption. The goal is to minimize the sum, over jobs,
of completion time minus release time.

\begin{theorem}[List size and span]\label{thm:main}
For every integer \(m\ge1\) and every real \(\mu\ge1\), put
\(s=\min\{m,\mu\}\). For online total flow time,
\[
 \boxed{\quad s\ \le\ \CR_{\rand}(\mathcal L(m,\mu))
 \ \le\ \CR_{\detm}(\mathcal L(m,\mu))\ \le\ 24(1+s).\quad}
\]
One deterministic policy attains this upper bound without being
given \(m\) or \(\mu\). The lower bound still holds on the subclass in which all jobs
in each instance share a list disclosed, together with the release
schedule, before service starts. The bounds hold in continuous time and
for integer data in unit slots.
\end{theorem}

The policy tracks the largest gap revealed so far on each job. A long
list with a short span and a short list with a large span can occur
together. Section~\ref{sec:argument} explains why one rule handles both.
The key counting step charges waiting jobs to individual jobs still
unfinished offline, even when those jobs contain many operations.

\newpage
\subsection{What the scheduler observes}\label{sec:models}
\markright{Model and information}

\step{Service and cost}
Write \(y_j(t)\) for cumulative service to job \(j\) by time \(t\),
\(C_j\) for the first time it reaches \(p_j\), and
\(J(t)=\{j:r_j\le t<C_j\}\). Service before release or after completion
is forbidden. A job that never completes has infinite flow time. We use
\[
 F=\sum_j (C_j-r_j)=\int_0^\infty |J(t)|\,dt .
\]
For integer releases and sizes, the slotted model assigns one job
or idles in each unit slot. The integral then equals a sum over slots.
Our policies serve one job at a time. The lower bounds even allow
measurable time sharing with nonnegative rates summing to at most
one, including idling. Thus each \(y_j\) is nondecreasing and
1-Lipschitz. The optimum knows all releases and true sizes. We use a
work-conserving optimum with active set \(J^*(t)\). Shortest remaining
processing time (SRPT) is optimal~\cite{schrage}.

\step{Information and causality}
A job arrives with a distinct identifier and its list, with no
probability promise. At a candidate the scheduler observes completion
or continuation. It can infer a failed candidate from its own service
and the absence of completion. All service is irrevocable.
Simultaneous events precede further service.

Fix the random tape. Runs with the same advance information and the
same external events strictly before \(t\) must give each common
identifier identical service by \(t\). This applies across different
total job counts unless that count is announced. External events
include releases, disclosures and completions. The scheduler may
remember its actions, which are excluded from this history.

For an input class \(\mathcal I\), take
\[
 \CR_\gamma(\mathcal I)=\inf_{A\in\mathcal A_\gamma}
 \ \sup_{I\in\mathcal I}\frac{\E F_A(I)}{F_{\OPT}(I)},
 \qquad \gamma\in\{\detm,\rand\},
\]
where \(\mathcal A_\gamma\) denotes the indicated policy class.
The input is fixed independently of the tape. Expectation is over
the tape alone, with measurable costs in \([0,\infty]\). The bounds
are absolute. The number of jobs is unrestricted for fixed \(m,\mu\).

\step{Span versus prediction error}
The parameter \(\mu\) bounds uncertainty within each list.
Sizes across jobs can differ without bound. Taking \(\hat p_j=a_{j,1}\) gives
\(\hat p_j\le p_j\le\mu\hat p_j\). Hence the realized distortion of
these predictions in~\cite{balance} satisfies
\[
 \left(\max_j\frac{\hat p_j}{p_j}\right)
 \left(\max_j\frac{p_j}{\hat p_j}\right)\le\mu .
\]
It can be strictly smaller. For instance, if every job stops at its
first candidate, this product equals one for any list spans.

\step{Gradually revealed jobs}
With \(a_{j,0}=0\), write \(d_{j,i}=a_{j,i}-a_{j,i-1}\).
If \(p_j=a_{j,h}\), its realized operations have lengths
\(d_{j,1},\ldots,d_{j,h}\). In the sequential model the scheduler
sees just the first length at release, then each next length when
its predecessor finishes, or observes completion. An operation
occupies the half-open service interval between its two prefix sums.
Zero-length padding as in~\cite[Section~2]{esa} is skipped.
A list scheduler can report the first gap, then reveal the next gap
after each unsuccessful candidate, without knowing \(h\).
The upper bound transfers from operations to lists, and the lower
bound transfers from lists to operations.

\newpage
\section{Why the smaller parameter governs the ratio}\label{sec:argument}
\markright{The two regimes}

The proof uses a volume estimate for every realized prefix and a
family of distributions on a common list. The two estimates are proved
in Sections~\ref{sec:upper} and~\ref{sec:lower}, independently of
Theorem~\ref{thm:main}.

For an increasing list \(S=\{a_1,\ldots,a_\ell\}\), put \(a_0=0\) and
define
\begin{equation}\label{eq:rho}
 d_i=a_i-a_{i-1},\qquad
 \Delta_i=\max_{1\le u\le i}d_u,\qquad
 \rho(S)=\max_{1\le i\le \ell}\frac{a_i}{\Delta_i}.
\end{equation}
The first gap counts. In the operations model apply the same
definition to the prefix sums of the actual positive operations.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For any prefix of any job in \(\mathcal L(m,\mu)\),
\[
 \frac{a_{j,i}}{\Delta_{j,i}}
 \le \min\left\{ i,\frac{a_{j,i}}{a_{j,1}}\right\}
 \le \min\{m,\mu\}.
\]
Indeed \(a_{j,i}\) is the sum of \(i\) gaps of length at most
\(\Delta_{j,i}\), and \(\Delta_{j,i}\ge a_{j,1}\).
Theorem~\ref{thm:upper} with \(\beta=2\) bounds the ratio by
\(24(1+s)\) using only the successive gaps. This proves the upper
bound on the entire class.

If \(s=1\), every list is a singleton and SRPT attains one.
Otherwise Theorem~\ref{thm:family} gives a randomized lower bound
\(L(S)\ge\rho(S)\) for any one shared list.
Two choices attain the required lower bound while using all \(m\)
entries and the full span \(\mu\) in the real model.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Range & Common list & Lower bound\\
\midrule
\(1<\mu\le m\) &
\(a_i=1+(i-1)(\mu-1)/(m-1)\) &
\(\rho(S)=\mu\)\\
\(\mu\ge m\ge2\) &
\(1,2,\ldots,m-1,\mu\) &
\(L_m=m\)\\
\bottomrule
\end{tabular*}
\end{center}

In the first row every gap is at most one. In the second the first
\(m-1\) gaps equal one and the last is at least one. Equation~\eqref{eq:L}
credits one unit for the final gap even when it is arbitrarily large,
so \(L_m=(m-1)+\min\{1,\mu-(m-1)\}=m\).
For slots take a large integer \(k\), first gap \((m-1)k\), and
each of the other \(m-1\) gaps equal to
\(d=\lfloor k(s-1)\rfloor\). Then \(0<d\le(m-1)k\), so the final
prefix ratio and the span are both \(1+d/k\le s\). These values
approach \(s\) from below or attain it. This handles every real
\(\mu\), allowing the integer list to vary with \(k\).
The middle inequality follows by including deterministic policies
in the randomized class.
\end{proof}

\step{The distinction between a class and a list}
Fix \(m\ge3\) and \(\mu=2^{m-1}\). The second row forces ratio at
least \(m\). The list \(1,2,4,\ldots,2^{m-1}\) has the same number
of entries and the same endpoints, yet its prefix parameter is two.
Theorem~\ref{thm:upper} gives a constant bound for this list.
Thus the worst-case dependence on \(m,\mu\) allows substantially
easier individual lists.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=.62cm,y=1cm,font=\small]
\draw[thin,slate] (0,0) -- (16,0) (0,-.83) -- (16,-.83);
\foreach \x in {1,2,3,4,16}{
  \fill[ink] (\x,0) circle (2.6pt);
  \node[above,text=ink] at (\x,.04) {\(\x\)};
}
\foreach \x in {1,2,4,8,16}{
  \draw[sea,line width=1pt,fill=white] (\x,-.83) circle (2.6pt);
  \node[below,text=sea] at (\x,-.87) {\(\x\)};
}
\node[left,text=ink] at (-.15,0) {Unit prefix};
\node[left,text=sea] at (-.15,-.83) {Doubling};
\node[right] at (16.45,0) {\(\rho=4\)};
\node[right] at (16.45,-.83) {\(\rho=2\)};
\end{tikzpicture}
\captionof{figure}{Two common lists with \(m=5\) and \(\mu=16\).
The first four unit gaps give the upper row a prefix ratio of four.
Every prefix in the lower row has ratio at most two.}
\label{fig:gaps}
\end{minipage}
\end{center}

\newpage
\subsection{What the two parameters capture}\label{sec:prior}
\markright{Prior work and scope}

\step{Comparing with an interval}
Suppose a job reports only the interval from its smallest to its
largest possible size. Using the lower endpoint as a prediction already
gives an \(O(\mu)\) guarantee in the integer model
\cite[Theorem~1.1]{balance}. This dependence can be necessary.
Take \(m\ge\mu\) in the first row of the proof of
Theorem~\ref{thm:main} and reveal just the common interval to obtain
the same lower bound \(\mu\). With a
finite list, the guarantee stops growing once the span exceeds the
number of candidates. No choice between different algorithms is needed.

If a numerical estimate \(\hat p_j\) obeys
\(p_j/\mu_2\le\hat p_j\le\mu_1p_j\) with a known upper error
factor \(\mu_1\), then \(\hat p_j/\mu_1\) is a certified lower estimate.
With sequential operations, Theorem~\ref{thm:estimate} applies at
\(\mu=\mu_1\mu_2\). It does not assume an arbitrary two-sided
estimate can be calibrated without such information.

\step{Estimates and delayed information}
Azar, Leonardi and Touitou~\cite{alt} give a randomized lower bound
for multiplicative distortion. Balance~\cite[Theorem~1.1 and Section~4.1]{balance}
uses a priority queue and a stack to obtain a linear dependence on
distortion without knowing it in advance. In the online-estimate
model, Gupta et al.~\cite[Definition~3.4 and Section~4]{late}
introduce effective classes and use two kinds of excess inequalities.
We adapt those classes to sequentially revealed operations. The
additional step is to choose the class intervals from the offline
unfinished jobs themselves. Revelation of the true size at a fixed
fraction of service~\cite{little} provides different information.
In the list model a short first candidate may be followed by an
arbitrarily large gap.

\step{The operations model}
Lindermayr, Sch\"afer, Schl\"oter and Stougie~\cite{esa} study
online flow time minimization with gradually revealed jobs. Their
Theorems~1 and~3 give deterministic bounds \(O(m^2)\) and
\(O(m_1m_2)\), where \(m_1\) counts chunks per job and \(m_2\)
counts operations per chunk, both maximized over the input.
Their Section~6 asks whether \(O(m)\) is possible.
In their unit-slot model, the next operation is revealed only when
the current one ends. The scheduler is told neither \(m\) nor a size
estimate. Theorem~\ref{thm:upper} gives a linear bound in exactly this
setting. The original quarter threshold of their Section~5.1 works,
as does a one-third threshold.
Counting chunks of offline unfinished jobs in~\cite[Section~5.4,
Eq.~(3)]{esa} introduces a factor \(m_1\). We charge each original
job a geometric sum. Together with the randomized \(\Omega(m)\)
lower bound of Lindermayr et al.~\cite[Theorem~27]{esa}, this gives
order \(m\) for either policy class. Our finite distribution also works
when all lists and releases are public.

\step{Tests}
In the two-operation case the first operation acts as an obligatory test.
The test itself uses service. For a pair \(S_j=\{a_j,b_j\}\), \(a_j<b_j\), its
length is \(a_j\) and the only possible positive continuation
\(b_j-a_j\) is known at release. In the integer model, the uniform-test
guarantee of~\cite[Theorem~4]{esa} applies when first lengths agree. Their
Theorem~5 concerns one specific policy, Operations-SRPT.
Our Theorem~\ref{thm:pairs} concerns all deterministic policies
and uses different first lengths.

\step{Where the extra factor went}
If a job with list \(\{1,3,7,15\}\) takes size 15, its four gaps
\(1,2,4,8\) start four different chunks under the classification below.
Counting all chunks of an unfinished offline job costs four units
even when the first three have been processed. Yet through each
successive gap the cumulative service stays below twice the size of
that gap. We exploit this volume estimate at thresholds chosen from
the offline jobs. A given job contributes progressively less as the
threshold increases.

\newpage
\section{Charging the backlog to jobs}\label{sec:upper}
\markright{The scheduling rule}

Write \(c_j=\lfloor\log_2\Delta_{j,i}\rfloor\) while job \(j\) is
in positive operation \(i\). Its class depends only on lengths already
revealed. A \emph{chunk} is a maximal run of operations of the same
running class, as in~\cite[Definitions~10--14]{esa}. The operation
which starts a chunk of class \(c\) has length at least \(2^c\).
Subsequent operations in that chunk may be arbitrarily short.

\subsection{One policy with two thresholds}

Maintain a waiting set \(Q\) and a stack \(P\). Here waiting means
that the current chunk has not received service yet. A job may have
completed earlier chunks. Take \(\beta=2\) or \(3\). At a release or
operation boundary perform the following steps.
\begin{enumerate}[label=\arabic*.]
\item If the top job finishes, remove it. If an operation ends but its
job continues, update its class. A strict increase moves the job from
the stack to \(Q\). Otherwise it remains on top. Insert all new
arrivals into \(Q\).
\item If \(Q\ne\varnothing\), \(|P|\le\beta|Q|\), and the smallest
waiting class is strictly below the top class, push one job of that
smallest class from \(Q\) onto \(P\). The empty stack has top class
\(+\infty\).
\item If the stack is nonempty, run its top job until the next event.
Otherwise both sets are empty, so wait for the next release.
\end{enumerate}

A push puts a minimum class on top, so one push suffices.
Any online tie choice among the minima works. For example, use
a fixed order on the visible identifiers. With priority for the
shortest active operation, \(\beta=3\) recovers the quarter threshold
of~\cite[Section~5.1]{esa}, since \(|P|\le3|Q|\) means
\(|Q|\ge |J(t)|/4\). For \(\beta=2\) the threshold is one third.
Repeating the decision between events changes nothing. The machine
is work-conserving. Every full step passes a release or completes an
operation, so a finite input has only finitely many steps.

\begin{theorem}[A single policy for all prefixes]\label{thm:upper}
Let \(\rho_I\) be the maximum of~\eqref{eq:rho} over realized
positive-operation sequences, and let \(m_2\) be the largest number
of positive operations in one chunk. Put
\(\Lambda=\min\{\rho_I,2m_2\}\).
The policy for gradually revealed jobs satisfies
\begin{equation}\label{eq:mainupper}
 |J(t)|\le 8(\beta+1)(1+\Lambda)|J^*(t)|
\end{equation}
at every non-event time, and the same factor bounds total flow time.
In particular the two thresholds give \(24(1+m)\) and \(32(1+m)\),
respectively, without advance knowledge of \(m\).
\end{theorem}

The proof will use just two size estimates. A waiting job of class
\(c\) still needs at least \(2^c\), since the entire first operation
of its current chunk remains. If all service a job has received
was in classes at most \(k\), then
\[
 y_j(t)\le\Lambda 2^{k+1}.
\] Indeed its last serviced operation has prefix
sum at most \(\rho_I\) times the maximum length through that operation.
This maximum is below \(2^{k+1}\). Also, there is at most one chunk
per class, giving the alternative bound
\[
 y_j(t)\le m_2\sum_{v\le k}2^{v+1}=2m_2\,2^{k+1}.
\]
A newly exposed but unstarted operation does not enter this estimate.

\newpage
\subsection{Two facts about the stack}
\markright{Waiting jobs and time cuts}

At a push the stack size increases by one and the waiting set loses
one job. The other events preserve the resulting inequality
\begin{equation}\label{eq:balance}
 |P|\le\beta|Q|+\beta+1,\qquad
 |J(t)|\le(\beta+1)(|Q|+1).
\end{equation}
Classes decrease strictly from the bottom to the top. Whenever
the machine runs a job \(y\) in the presence of a lower-class job,
the latter must be waiting and \(|P|>\beta|Q|\). Otherwise the rule
would have pushed a job of smaller class.

\begin{lemma}\label{lem:stack}
Suppose a lower-class job is present while \(y\) runs. There is a job
\(z\) immediately below \(y\) on the stack. If \(Q_0\) was the waiting
set just after the current push of \(z\), then \(Q_0\subseteq Q\) and
\(|Q\setminus Q_0|\le1\). In particular, at most one active job has
class below that of \(y\).
\end{lemma}
\begin{proof}
The inequality \(|P|>\beta|Q|\) with \(|Q|\ge1\) ensures a second
stack element. Every job of \(Q_0\) has class at least \(c_z\).
While \(z\) stays on the stack, no such job can be pushed, because
the top class is at most \(c_z\). Let \(P_0\) be the stack just
after that push. Currently only \(y\) is above \(z\). By
\eqref{eq:balance},
\[
 \beta|Q|<|P|=|P_0|+1
 \le\beta |Q_0|+\beta+2\le\beta(|Q_0|+2).
\]
The final inequality uses \(\beta\ge2\). All jobs below the class
of \(y\) lie outside \(Q_0\).
\end{proof}

Fix an observation time \(\tau\) in a busy period, away from events.
Both schedules have the same total workload at every time, so their
busy periods coincide. Restrict all time cuts to this busy period.
Split the online trajectory at releases, operation boundaries and
\(\tau\), using positive-length, half-open segments. Let \(c(t)\)
denote the class in service. For \(j\in Q(\tau)\) let \(u_j\) be
the start of this stay in \(Q\). Following the effective-class idea
of~\cite[Definition~3.4]{late}, set
\begin{equation}\label{eq:h}
 h_j=\min\{c_j(\tau),\max_{u_j\le t<\tau} c(t)\}.
\end{equation}
Thus \(p_j-y_j(\tau)\ge2^{h_j}\). For every integer \(k\), let \(s_k\) be the right endpoint
of the last segment of class at least \(k\) before \(\tau\), or the
start of the busy period if there is none. Our next two lemmas adapt
the cut and endpoint arguments of~\cite[Definition~4.1, Lemmas~4.6,
4.8 and 4.13, and Claim~4.12]{late} to a changing sequence of operations.

\begin{lemma}\label{lem:witness}
If some waiting job \(j\) has \(h_j=k\), the segment defining
\(s_k\) exists, and every active job on that segment has class at
least \(k\).
\end{lemma}
\begin{proof}
The segment occurs during the current wait of \(j\), whose class
is at least \(k\). Suppose a job \(i\) of class below \(k\) is present.
Apply Lemma~\ref{lem:stack} to the running job \(y\).
Certainly \(i\notin Q_0\). If \(j\in Q_0\), it has waited continuously
since the push of \(z\), including the positive segment on which \(z\)
ran immediately after its push. Both terms in~\eqref{eq:h} are at
least \(c_z>c_y\ge k\). Hence \(j\notin Q_0\) as well, contradicting
\(|Q\setminus Q_0|\le1\).
\end{proof}

\newpage
\subsection{Capacity after a cut}
\markright{Capacity after a cut}

Let \(O=J^*(\tau)\), \(o=|O|\ge1\) and \(U=Q(\tau)\setminus O\).
Only jobs in \(U\) need a separate count. Write \(e_i=y_i(\tau)\)
for service in the online schedule. For each \(i\in O\), including
jobs already finished online, let
\[
 \ell_i=\max_{r_i\le t<\tau}c(t).
\]
This maximum is over the entire online machine since the release of
\(i\), including its work on other jobs. Two consequences are
\begin{equation}\label{eq:labels}
 e_i\le\Lambda 2^{\ell_i+1},\qquad
 r_i\ge s_k\ \Longleftrightarrow\ \ell_i<k .
\end{equation}
Indeed, a release strictly before \(s_k\) sees a positive part of the
last high segment. A release exactly at its right endpoint misses it.

For a cut \(s\) let \(I_s=\{j:s\le r_j<\tau\}\). Let \(W(s)\)
be service in \([s,\tau)\) given online to jobs released before \(s\).
Offline capacity gives \(\sum_{j\in I_s\setminus O}p_j\le\tau-s\),
while \(\sum_{j\in I_s}e_j=\tau-s-W(s)\) by work conservation. Thus
\begin{equation}\label{eq:capacity}
 \sum_{j\in U\cap I_s}2^{h_j}
 \le \sum_{j\in I_s\setminus O}(p_j-e_j)
 \le W(s)+\sum_{i\in O\cap I_s}e_i .
\end{equation}
The use of original release times is essential. The offline schedule
could have served a job before the online policy exposed its current
chunk.

\begin{lemma}\label{lem:cuts}
At \(s_k\) we have \(W(s_k)\le\Lambda 2^k\), and at most two
jobs of \(U\) with \(h_j<k\) lie outside \(I_{s_k}\).
If \(h_j=k\) for some \(j\in Q(\tau)\), then \(W(s_k)=0\) and
there is at most one such exception.
\end{lemma}
\begin{proof}
If the cut is the start of the busy period, there are no old jobs
with work left. Otherwise consider the last segment of class at
least \(k\). At most one job on that segment has class below \(k\),
by Lemma~\ref{lem:stack}. It is the only old job that can receive
service after the cut, because classes never decrease. Its entire
service up to \(\tau\) was in classes at most \(k-1\), so it contributes
at most \(\Lambda 2^k\).

The running job on the last high segment may be promoted precisely
at \(s_k\). Its new waiting interval then misses the segment. Count
it as a second possible exception. Any other old job of class at least
\(k\) cannot move from the stack into \(Q\) without further high-class
service. If it was waiting and still waits, the segment gives
\(h_j\ge k\). These cases cover every old job that can be in \(U\).
Under the additional hypothesis, Lemma~\ref{lem:witness} excludes the
low-class exception, leaving only the possible promotion.
\end{proof}

\step{Why the endpoint exception matters}
At time zero release jobs with lists \(\{2,6\}\) and \(\{3,103\}\),
both taking their larger value. Break the initial tie in favor of the
first job. At time 2 release six jobs with list \(\{1,101\}\), all
of size 101. The first job moves from class 1 to class 2 at time 2.
In each of the next six slots a newly tested unit operation gives
way to a larger class. At \(6<\tau<7\) the second original job
witnesses \(s_1=2\), while the first has effective class zero and
has already finished under SRPT. Its original release precedes
\(s_1\), exactly the exception in Lemma~\ref{lem:cuts}.

The two bounds play different roles. The zero term \(W(s_k)\) lets
us count many lower classes at once. The cut \(s_{k+1}\) can incur
old work, but its cost is small when measured in units of \(2^k\).

\newpage
\subsection{Grouping by the offline labels}
\markright{Paying once per offline job}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Sort the distinct labels of \(O\) as \(g_1<\cdots<g_q\) and set
\(g_{q+1}=+\infty\). Group \(U\) by effective class into
\[
 (-\infty,g_1),\quad [g_1,g_2),\quad\ldots,\quad [g_q,+\infty).
\]
There are at most \(o+1\) groups. Consider a nonempty group
\([g,g')\) with finite left endpoint and largest occupied class \(k\).
Let \(L\) of its jobs have \(h_j<k\) and \(H\) have \(h_j=k\). Put
\[
 V_g=\Lambda\sum_{i\in O:\,\ell_i\le g}2^{\ell_i+1}.
\]
There is no offline label in \((g,k]\). By~\eqref{eq:labels} the
last sum in~\eqref{eq:capacity} is at most \(V_g\) for both cuts
\(s_k,s_{k+1}\). Apply Lemma~\ref{lem:cuts} at those cuts to get
\begin{align}
 L &\le 1+V_g/2^g, \label{eq:cutone}\\
 2^gL+2^kH &\le V_g+(2+2\Lambda)2^k. \label{eq:cuttwo}
\end{align}
In~\eqref{eq:cutone} the witness is a waiting job with effective class \(h_j=k\).
In~\eqref{eq:cuttwo} all group members have class below \(k+1\)
in the effective classification. Each of the two exceptions can
remove at most \(2^k\) from the left side. The old work costs at most
\(\Lambda 2^{k+1}\). The exceptional jobs at the two cuts need not agree.

Write \(\alpha=2^{g-k}\). Add \(1-\alpha\) times~\eqref{eq:cutone}
to~\eqref{eq:cuttwo} divided by \(2^k\). Both parts of the group
now use a single copy of the volume term, giving
\begin{equation}\label{eq:group}
 L+H\le 3+2\Lambda-\alpha+V_g/2^g .
\end{equation}
In the leftmost group both offline sums vanish. The first cut gives
\(L\le1\), the second \(H\le2+2\Lambda\). Empty groups cost nothing.

Each offline job enters at its own label and contributes to a
geometric series over distinct integers. Consequently
\[
 \sum_{g\in\{g_1,\ldots,g_q\}}V_g/2^g
 \le 2\Lambda\sum_{i\in O}\sum_{v=0}^{\infty}2^{-v}
 =4\Lambda o .
\]
We obtain \(|U|\le(3+2\Lambda)(o+1)+4\Lambda o\le(6+8\Lambda)o\).
Now \(|Q|\le |U|+o\), so~\eqref{eq:balance} gives
\(|J(\tau)|\le(\beta+1)(8+8\Lambda)o\).
Integrating proves the flow bound. There are finitely many events,
and \(\rho_I\le m\) by~\eqref{eq:rho}.
\end{proof}

\step{What the chunk bound implies}
For the quarter threshold the factor is at most
\(32(1+2m_2)\le96m_2\), even when \(m_1\) is unbounded.
This differs from the tightness discussion for \(m_2=1\)
in~\cite[Sections~1.1 and 6]{esa}. After dropping zero-length padding,
consecutive unit operations in each construction belong to a single
chunk. All positive operations in the example for Theorem~26 have
class zero. In the example for Theorem~27 each job can have at most
one further class at its last operation. Both lower bounds are stated
in terms of \(m\). Neither construction gives a growing lower bound
in \(m_1\) when \(m_2=1\).

\newpage
\section{Lower bounds with the whole list visible}\label{sec:lower}
\markright{A lower bound for one list}

The previous policy ignores every gap beyond the current operation.
To test the power of advance information we now let the scheduler
see all lists and all release times before it starts. Even the
distribution used to choose the lengths may be public.

For a list \(S\) with the notation of~\eqref{eq:rho}, put
\begin{equation}\label{eq:L}
 L_1=1,\qquad
 L_h=\frac{a_{h-1}+\min\{d_h,\Delta_{h-1}\}}{\Delta_{h-1}}
 \quad(2\le h\le \ell),\qquad L(S)=\max_{h\le \ell}L_h .
\end{equation}
If \(d_h\le\Delta_{h-1}\) then \(L_h=a_h/\Delta_h\).
Otherwise \(L_h=1+a_{h-1}/\Delta_{h-1}>a_h/\Delta_h\). Thus
\(\rho(S)\le L(S)\le\min\{\ell,1+\rho(S)\}\).

\begin{theorem}[List families]\label{thm:family}
Let \(\lists\) be any nonempty family of lists. Each list may be
used arbitrarily often and any entry may be the true size. Write
\(R=\sup_{S\in\lists}\rho(S)\). Then
\[
 \sup_{S\in\lists}L(S)\le\CR_{\rand}(\lists)
 \le\CR_{\detm}(\lists)\le 24(1+R).
\]
The lower bound for a particular \(S\) holds using only that list,
even with the advance information above. For any fixed \(S\) and
\(\varepsilon>0\), the bound \(L(S)\) also holds for the class of
pairwise disjoint lists \(\lambda_j S\) with real scales
\(1\le\lambda_j\le1+\varepsilon\).
\end{theorem}

\begin{proof}
For the upper bound, each realized prefix has parameter at most
that of its full list. Apply Theorem~\ref{thm:upper} with \(\beta=2\).
For the lower bound, fix a list and a prefix ending at \(a_h\),
\(h\ge2\). The case \(h=1\) is immediate. Write
\[
 a=a_1,\quad B=a_h,\quad D=\Delta_{h-1},\quad \xi=(d_h-D)_+ .
\]
In particular, \((B-\xi)/D=L_h\). Release \(n\) initial jobs at zero.
For \(0<\theta<1\), choose their sizes independently with law
\[
 \Pr(X=a_i)=(1-\theta)\theta^{i-1}\quad(1\le i<h),\qquad
 \Pr(X=B)=\pi=\theta^{h-1}.
\]
The list is unchanged even if \(h<\ell\). Geometric and memoryless input laws occur in related lower
bounds~\cite{mpt,late,esa}. In the construction of~\cite[Theorem~27]{esa}
the final operation can carry an unbounded remainder. We need
finite support and must handle a possibly large last gap. The excess \(\xi\) occurs only on jobs of size \(B\),
of which there are \(n\pi\) in expectation.

\step{Bounding the work hidden in a live job}
For analysis only set \(X'=X-\xi\1_{\{X=B\}}\).
The final gap of \(X'\) is positive and at most \(D\).
For fixed \(x\ge0\), conditional on \(X'>x\), the distance to the
next support point is at most \(D\). Each additional gap is reached
with conditional probability \(\theta\) times that for the preceding
one. Hence \(\E (X'-x)_+\le D\Pr(X'>x)/(1-\theta)\), also valid
when the conditioning event has probability zero. It follows that
\begin{equation}\label{eq:residual}
 \E (X-x)_+\le \frac{D}{1-\theta}\Pr(X>x)+\pi\xi .
\end{equation}

\newpage
\markright{From work to expected flow}
\step{Adaptive service}
Fix \(t\ge0\), the random tape and every input size except that
of one initial job \(j\). In the run in which \(j\) has size \(B\),
let \(x\) be its service by \(t\). This choice of \(x\) is independent
of the actual draw \(X_j\). In the actual run the job's remaining
work equals \((X_j-x)_+\), and it is active exactly when \(X_j>x\).
Indeed, the services agree until the first differing completion.
If \(x<X_j\), neither run has reached \(X_j\). Conversely, if the
actual job is still alive at \(t\), its service is below \(X_j\),
so the other run has the same service. Thus equality at a candidate
counts as completion. The argument never runs the policy on \(X'\).

Let \(W_A(t)\) be total remaining work online. All later jobs will
have size \(a\le D\) and the same list \(S\). They need no excess term
in~\eqref{eq:residual}. Summing and removing the conditioning gives
\begin{equation}\label{eq:work}
 \E W_A(t)\le \frac{D}{1-\theta}\E |J(t)|+n\pi\xi .
\end{equation}

\step{A fixed sequence of releases}
Let \(Y=X\1_{\{X<B\}}\) and \(T=n\E Y\).
Release one size-\(a\) job at each time \(T+ia\), \(0\le i<M\).
The start time uses the distribution alone. Throughout \([T,T+Ma)\)
the new work released by \(t\) is at least \(t-T\), so
\[
 \E W_A(t)\ge n\E X+(t-T)-t=nB\pi .
\]
Subtracting the last term of~\eqref{eq:work} leaves
\(n\pi(B-\xi)\). In particular,
\begin{equation}\label{eq:meanqueue}
 \E|J(t)|\ge (1-\theta)n\pi L_h .
\end{equation}

Offline, run the initial jobs of size below \(B\) one at a time
until they are exhausted or \(T\) is reached. Their total work \(Z\)
has mean \(T\) and variance at most \(nB^2\). At most one short job
is partially processed, so at most \(1+(Z-T)_+/a\) short jobs remain.
Serve each subsequent arrival immediately. The expected number
of active jobs throughout the new sequence is at most
\(n\pi+2+B\sqrt n/a\), since \(\E(Z-T)_+\le B\sqrt n\).
Before and after this interval the total cost is at most \(n(T+nB)\).

Suppose a finite factor \(C\) holds on every fixed input.
Then every input in this finite support has finite expected cost,
so almost every tape completes all of them. The pointwise argument
above applies on these tapes. We can interchange the finite input
average and the expectation over tapes. Averaging the guarantee
over the input gives \(\E F_{\ALG}\le C\E F_{\OPT}\). Thus
\[
 C\ge\frac{Ma(1-\theta)n\pi L_h}
 {Ma(n\pi+2+B\sqrt n/a)+n(T+nB)} .
\]
The cost comparison averages both sources of randomness.
First take \(M\to\infty\), then \(n\to\infty\) with \(\pi>0\) fixed,
and only then take \(\theta\downarrow0\). This gives \(C\ge L_h\).
For integer data one may round \(T\) up, losing less than one unit
in the lower bound on expected work. The offline bound holds with
the rounded time since the positive part of the short-work excess
can only decrease. The same limits apply.
Maximizing over the prefix and taking the supremum over lists gives
the claimed lower bound. There is no uniform bound on the required
sample size as \(\theta\) decreases.

\step{A two-point example}
With \(S=\{1,100\}\), directly using the largest gap would replace
\(D\) by \(99\) and yield only \(100/99\). Here \(D=1\) and
\(\xi=98\). The amount of work used in~\eqref{eq:meanqueue}
is \(100n\pi-98n\pi=2n\pi\). The proof gives a lower bound of
two even though a job that survives its first unit is immediately
known to be long.

\newpage
\markright{Disjoint lists and sharp cases}
\step{Disjoint lists}
Choose \(0<\eta\le\varepsilon\) and pick scales in
\([1,1+\eta]\) before sampling. Each new scale need only avoid the
finitely many values \(\lambda_i a_u/a_v\) that would create a shared
entry with an earlier list. Put \(B_n=\sum_{j=1}^n\lambda_j\).
Use sizes \(\lambda_jX_j\) and \(T=B_n\E Y\). Release the later jobs
back to back, each with its own first size \(\lambda_j a\).
The interval has length \(A_M\ge Ma\). On it the scaled form of
\eqref{eq:work} gives
\[
 B_n B\pi\le \E W_A(t)\le
 \frac{(1+\eta)D}{1-\theta}\E|J(t)|+B_n\pi\xi .
\]
The online queue bound~\eqref{eq:meanqueue} loses at most a factor
\(1+\eta\). The standard deviation of the initial short work is at most
\((1+\eta)B\sqrt n\), and any unstarted short job still needs at least
\(a\). In the flow comparison, the actual length \(A_M\) appears
on both sides. More precisely,
\[
 C\ge\frac{A_M(1-\theta)n\pi L_h/(1+\eta)}
 {A_M\big(n\pi+2+(1+\eta)B\sqrt n/a\big)+n(T+n(1+\eta)B)}.
\]
The same limits, followed by \(\eta\downarrow0\), prove the claim.
For rational base lists choose rational scales and round \(T\) up
as above. A common denominator fixed before sampling gives integer
examples by rescaling the entire instance, including the base list.
With a fixed integer base list and a fixed time unit, the bounded
scale range can preclude arbitrarily many disjoint lists.
\end{proof}

\section{Further consequences}\label{sec:exact}
\markright{Estimates and operations}
\subsection{A lower estimate and hidden operations}\label{sec:estimate}

Consider a different input class. At release give the
scheduler a certified lower estimate \(p_j^->0\) of total
size and the first operation. The other operations, at most \(m-1\)
in number, are revealed sequentially. Assume
\(p_j^-\le p_j\le\mu p_j^-\). The estimate need
not be an operation boundary.

\begin{theorem}[Lower estimates]\label{thm:estimate}
For this class the bounds of Theorem~\ref{thm:main} hold in both
time models. Neither parameter is needed by the policy. Even a common
first length and a common estimate suffice for the lower bound.
Without any estimate the sequential class has both ratios in
\([m,24(1+m)]\).
\end{theorem}
\begin{proof}
For the upper bound set \(B_j=\max\{p_j^-,d_{j,1}\}\),
using the first positive operation. In slots round the lower estimate
up first, preserving \(B_j\le p_j\) for integer sizes.
Report a first operation of length \(B_j\) to the policy of
Theorem~\ref{thm:upper}. While serving those units, keep track of the
actual operation boundaries but withhold them from the policy.
There is no possible completion before \(B_j\). At that point report
completion, the rest of the current operation if inside one, or the
next positive operation if on a boundary. Then resume normal feedback.

The new endpoints are \(B_j\) and all original endpoints strictly
above it. Since \(B_j\ge d_{j,1}\), their count is at most \(m\).
Each prefix has largest gap at least \(B_j\), so its ratio is at most
\(p_j/B_j\le\mu\). The simulation preserves the actual service
trajectory, releases and total sizes. Thus Theorem~\ref{thm:upper} gives \(24(1+s)\)
with \(s=\min\{m,\mu\}\). Without the estimate use the original
operations and the bound \(24(1+m)\).

Conversely a list scheduler can simulate any such policy by setting
\(p_j^-=a_{j,1}\) and revealing successive gaps up to
completion. The common-list instances of Theorem~\ref{thm:main}
give the lower bound, keeping the number of realized positive
operations hidden. For the unrestricted sequential class use \(\{1,\ldots,m\}\) and
omit the estimate. The simulated policy sees unit operations until
completion, with zero padding allowed.
\end{proof}

\newpage
\subsection{Exact ratios for common lists}
\markright{When constants matter}

\begin{theorem}[Exact common lists]\label{thm:exact}
For a common list with no gap larger than its first entry, both ratios
equal its span. For \(m\ge2\), a common list
\(\{a,2a,\ldots,(m-1)a,H\}\) with \(H>(m-1)a\) has both ratios
equal to \(\min\{m,H/a\}\). If \(H\ge ma\), the class of pairwise
disjoint lists with real scales in Theorem~\ref{thm:family} has both ratios
equal to \(m\).
\end{theorem}

\begin{proof}
We reprove the run-to-completion bound of~\cite[Theorem~5.5]{mpt}.
Let all sizes lie in \([a,b]\). For nonidling FIFO and SRPT, write
\(R_j(t)\) for remaining work, \(w_j\) for waiting time and
\(W(t)\) for total workload. Then
\begin{equation}\label{eq:fifo}
 \int_0^\infty W(t)\,dt-\frac12\sum_j p_j^2
 =\sum_j\int_{\text{times when }j\text{ waits}} R_j(t)\,dt .
\end{equation}
When job \(j\) runs, its remaining work decreases at unit rate.
Its service intervals therefore contribute
\(\int_0^{p_j} x\,dx=p_j^2/2\), even with preemptions.
The two schedules have identical workload curves.
Every waiting FIFO job is unstarted, whereas a waiting job in the
optimum has at most \(b\) units left. Consequently
\(a\sum_jw_j^{\rm FIFO}\le b\sum_jw_j^*\).
Adding the common service cost gives \(F_{\rm FIFO}\le(b/a)F_{\OPT}\).
Interpolate linearly within integer slots.

If all gaps are at most \(a=a_1\), the final prefix gives
\(\rho(S)=b/a\) with \(b=\max S\), proving equality. For the second
family in the theorem, \eqref{eq:L} gives
\(L_m=\min\{m,H/a\}\). FIFO suffices for \(H\le ma\).

For \(H\ge ma\) release the realized gaps as independent virtual jobs
at the original release time, as in~\cite[Theorem~2]{esa}. Gaps are
nondecreasing. The residual length of the first unfinished gap is at most
the length of any successor, so choosing the job closest to its next candidate
implements virtual SRPT, breaking ties in chain order. Online job flow
is at most its virtual flow. The original optimum gives a feasible
virtual schedule of flow at most \(mF_{\OPT}\), since each job has at
most \(m\) operations and each ends by the job's completion. SRPT
optimality proves the bound. Scaling each chain preserves the order.
\end{proof}

The lists \(\{2,3,4\}\) and \(\{1,2,4\}\) both have \(\rho=2\).
Their exact competitive ratios are 2 and 3, respectively. In particular,
\(\rho\) determines the order but does not determine the exact ratio.

\subsection{Why the order bound need not be exact}\label{sec:pairs}

By Theorem~\ref{thm:exact}, both common lists in the proof of
Theorem~\ref{thm:main} have ratio exactly \(s\). Job-specific lists
can force a larger deterministic ratio.

\begin{theorem}[Different pairs]\label{thm:pairs}
For every deterministic policy \(A\) and every \(\delta>0\), there
is a finite input \(I\) with exactly two candidates per job such that
\(F_A(I)>(3-\delta)F_{\OPT}(I)\). This holds with integer releases and candidates of
span at most \(47/19\), even if the policy knows the job count and
the span bound and may split service continuously. The list of
each job is given at its release. Future jobs are unannounced.
\end{theorem}

By simulation this also applies to at most two positive operations.
Appendix~\ref{sec:appendix} uses unannounced releases and a deterministic
trajectory. No randomized lower bound of three follows.

\newpage
\appendix
\section{The deterministic obstruction for pairs}\label{sec:appendix}
\subsection{A choice between three unfinished jobs}\label{sec:choice}
\markright{Three unfinished jobs}

Use time zero for the release of a third job \(Z\). There are two
earlier jobs \(X,Y\) in this round. The schedule may also spend time
on jobs from other rounds. The size of \(X\) has been fixed, and it
has at least \(x\) work left online. For \(Y\) both choices are still
possible. It needs \(r\) more service if short and \(r+d\) if long.
Write \(W=x+r\). Assume the following offline schedules exist for
the jobs of this round.
\begin{itemize}
\item If \(Y\) is short, one old job can be finished by time zero,
and both can be finished by time \(W\).
\item If \(Y\) is long, one old job can be finished by time \(c\ge0\).
\end{itemize}
These promises can use different schedules. Give \(Z\) the list
\(\{z,2z\}\). We require
\begin{equation}\label{eq:margin}
 r-c\ge1,\qquad x-z\ge1,\qquad r+d-z-c\ge1,\qquad
 2z-x-r\ge1 .
\end{equation}
Here \(r,z,x,d\) are positive. In particular \(z-r\ge2\)
and \(z<W<2z\).

\begin{lemma}\label{lem:three}
For some choices of \(Y,Z\) and a cutoff at most \(2z+c\), the
offline schedule can leave at most one job from this round. Each
of the three still needs at least \(1/2\) unit online.
\end{lemma}
\begin{proof}
Simulate the policy with \(Y,Z\) both long and no further releases
in the interval of interest. Let \(u(s),v(s)\) be their respective
amounts of service during \([0,s]\). A change to a short size preserves all
observations until that job reaches its first candidate.
Figure~\ref{fig:tree} records the tests in their order of use.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
test/.style={draw=ink,rounded corners=2pt,fill=ink!4,inner xsep=5pt,inner ysep=5pt},
leaf/.style={draw=sea,rounded corners=2pt,fill=sea!4,inner xsep=6pt,inner ysep=4pt,align=center},
edge/.style={-{Stealth[length=2mm]},draw=slate,line width=.7pt},
tag/.style={font=\footnotesize,text=slate,fill=white,inner sep=1.5pt}]
\node[test] (a) at (0,0) {\(u(z)\ge r-1/2\)};
\node[test] (b) at (5.0,0) {\(v(z)<z-1/2\)};
\node[test] (c) at (10,0) {\(u(W)<r-1/2\)};
\node[leaf] (d) at (0,-1.58) {1.\ Long, short\\\(z+c\)};
\node[leaf] (e) at (5.0,-1.58) {2.\ Short, short\\\(z\)};
\node[leaf] (f) at (9,-1.58) {3.\ Short, long\\\(W\)};
\node[leaf] (g) at (12.2,-1.58) {4.\ Long, long\\\(2z+c\)};
\draw[edge] (a) -- node[tag]{no} (b);
\draw[edge] (b) -- node[tag]{no} (c);
\draw[edge] (a) -- node[tag]{yes} (d);
\draw[edge] (b) -- node[tag]{yes} (e);
\draw[edge] (c) -- node[tag]{yes} (f);
\draw[edge] (c.east) -| node[tag,pos=.59]{no} (g.north);
\end{tikzpicture}
\captionof{figure}{Each leaf gives the true types of \(Y,Z\), in that order,
and the relative cutoff. The policy sees only ordinary completion
feedback. The construction uses a separate all-long simulation.}
\label{fig:tree}
\end{minipage}
\end{center}

\step{Case 1}
Suppose \(u(z)\ge r-1/2\). Make \(Y\) long and \(Z\) short.
Since \(v(z)\le z-r+1/2<z\), the history through relative time \(z\)
is unchanged. Stop at \(z+c\). Job \(Y\) still needs at least
\(r+d-z-c\ge1\). The other two together received at most
\(z+c-r+1/2\), leaving at least \(r-c-1/2\ge1/2\) on \(Z\)
and more on \(X\). Offline one can finish an old job by \(c\)
and then run \(Z\).

\step{Case 2}
If \(u(z)<r-1/2\) and \(v(z)<z-1/2\), make both short and stop
at \(z\). Neither observation point has been reached and \(X\)
still needs at least \(x-z\ge1\). Offline one can finish an old
job by zero and then process \(Z\).

\step{Case 3}
In the remaining cases \(v(z)\ge z-1/2\). Keep \(Z\) long.
If \(u(W)<r-1/2\), make \(Y\) short and stop at \(W\).
The observation for \(Y\) still has not occurred. Job \(Z\) needs
at least \(2z-W\ge1\), and \(X\) needs at least
\(x-W+z-1/2=z-r-1/2\ge3/2\). Offline both old jobs can finish.

\newpage
\markright{Choosing the third release}
\step{Case 4}
Otherwise \(u(W)\ge r-1/2\). Keep both long and stop at \(2z+c\).
The two lower bounds on service apply together in this run.
The remaining amounts on \(X,Y,Z\), respectively, are at least
\[
 x-z+r-c-1,\qquad r+d-z-c-1/2,\qquad r-c-1/2 .
\]
By~\eqref{eq:margin} these are at least \(1,1/2,1/2\). Offline
an old job can finish by \(c\), followed by \(Z\).
\end{proof}

\subsection{Forcing the four margins}\label{sec:force}

Now measure time from the start of the round. Release \(A,B\) at
zero with the two lists
\[
 S_A=\{95,235\},\qquad S_B=\{100,180\}.
\]
Simulate both long. Write \(v_B(t)\) for online service to \(B\)
and \(U(t)=t-v_B(t)\). This upper bound on service to \(A\)
includes idling and service to earlier rounds. At each integer time
through 178 apply the first applicable rule in Table~\ref{tab:release}.
If none applies, continue. At the stopping time \(t\) release \(Z\)
with list \(\{z,2z\}\) and use Lemma~\ref{lem:three} relative to \(t\).

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{The first applicable rule determines the time and
list of \(Z\). Rule I takes precedence at both 131 and 178.}
\label{tab:release}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrl@{}}
\toprule
Rule & Condition & \(p_A\) & \(c\) & \(z\)\\
\midrule
I & \(v_B(t)\ge96\) & 95 & 0 & \(\lceil(195-t)/2\rceil+1\)\\
II & \(t=131\) and \(U(131)\ge104\) & 235 & 49 & 103\\
III & \(t=178\) & 235 & 2 & 80\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

Set \(X=A\), \(Y=B\), \(r=100-v_B(t)\), \(d=80\) and
\(x=p_A-U(t)\). The identity \(W=x+r=p_A+100-t\) holds even
when \(X\) has more than \(x\) left. We check that both choices
for \(B\) remain possible and that~\eqref{eq:margin} holds.

\step{Rule I}
Since this is the first integer crossing, \(96\le v_B(t)<97\)
and \(t\ge96\). Thus \(U(t)\le82\) and neither first candidate
has been reached. Fix \(p_A=95\). Then \(3<r\le4\), \(x\ge13\)
and \(W\le99\). In particular,
\[
 x-z\ge (x-r)/2-3/2\ge3,\qquad
 r+d-z-c>32,\qquad 2z-W\ge2 .
\]
Here \(z\le51\). Offline \(A\) can finish by \(t\), and if \(B\)
is short both old jobs can finish by \(t+W=195\).

\step{Rule II}
We have \(104\le U(131)\le131\), so \(x\ge104\), \(r\ge73\)
and \(W=204\). In particular the service to \(B\) is small enough
that even after reserving \(c=49\) for offline work there is still
slack in its first test. The four margins in~\eqref{eq:margin}
are at least
\[
 73-49=24,\quad 104-103=1,\quad
 73+80-103-49=1,\quad 206-204=2 .
\]

\step{Rule III}
Here \(v_B(178)<96\) and \(U(131)<104\). Consequently
\(82<U(178)\le U(131)+47<151\). Hence \(x>84\), \(r>4\)
and \(W=157\). The first three margins exceed \(2,4,2\)
respectively and the fourth is 3.

In II and III, \(A\) keeps its simulated size and \(B\) has not
reached 100. If \(B\) is short, offline can finish it at 100 and
both old jobs by \(t+W=335\). If \(B\) is long, it can finish at
\(180=t+c\). This proves the required offline promises.

\newpage
\markright{Amplifying the backlog}
Each round takes less than 400 time units. Indeed \(t+2z+c\)
is at most 280, 386 and 340 under the respective rules.
The total work released in a round is at most \(235+180+206=621\).
All cutoffs and releases are integral, even if the online service
is fractional. The greatest list span is \(235/95=47/19\).

\subsection{Preserving the gap in total flow time}\label{sec:amplify}
\begin{proof}[Proof of Theorem~\ref{thm:pairs}]
Fix \(q,M\ge1\) and tell the policy the number of jobs \(3q+M\) if
it requests this information. Use \(q\) consecutive rounds. Start the
first at zero and each subsequent round at the preceding cutoff.
Multiply the sizes and relative times of round \(i\) by
\(s_i=4\cdot2048^{q-i}\). The calculations apply in normalized time
because service to earlier work only consumes capacity. In particular
the policy need not behave identically at different scales. Each
normalized trajectory separately meets the hypotheses of
Lemma~\ref{lem:three}.
Offline, use the promised schedule in each round and defer its
remaining job to the end. This use of decreasing scales and a final
stream of jobs is related to~\cite[Proposition~6.1 and Theorem~6.2]{little}.

For a fixed deterministic policy, the construction specifies a single
finite input by induction. Simulate only up to the required decision
times. If the total count is known, place all still unspecified releases
temporarily beyond the simulated interval. Each change of type is
made on a prefix indistinguishable up to the point used by the proof.
The next release at a cutoff cannot affect earlier service. Thus the
final fixed input reproduces the required decisions. The same argument
would not fix one input independently of a hidden random tape.

At the last cutoff \(T\), each job of round \(i\) still needs more than
one unit. Its residual at its own cutoff was at least \(s_i/2\), and
the entire subsequent time before \(T\) is bounded by
\[
 400\sum_{j>i}s_j < (400/2047)s_i < s_i/4 .
\]
Release \(M\) jobs of true size 1 and list \(\{1,2\}\), one per unit
starting at \(T\). At time \(T+u\), \(0\le u<M\), completing \(k\)
old jobs has used at least \(k\) units. At least \(k\) new jobs
therefore remain. The online queue has size at least \(3q\) throughout.
Offline, immediate service to each new job keeps the queue at most
\(q+1\). Writing \(S_0=\sum_i s_i\), we obtain
\[
 F_{\ALG}\ge 3qM,\qquad
 F_{\OPT}\le(q+1)M+3q(400+621)S_0 .
\]
The last term charges at most \(3q\) old jobs for at most \(400S_0\)
time before the stream and \(621S_0\) time after it. These bounds are
uniform over the branches taken by the algorithm. In particular,
\[
 \frac{F_{\ALG}}{F_{\OPT}}\ \ge\
 \frac{3q}{q+1+3063q S_0/M}.
\]
For \(0\le C<3\), choose \(q\) first so that \(3q>C(q+1)\).
Now \(S_0\) is fixed. Take an integer \(M\) large enough that
\(3063CqS_0/M<3q-C(q+1)\). Both choices precede the simulations,
and the resulting ratio exceeds \(C\). In particular, for a strict
violation of two, \(q=3\) and \(M>18\cdot1021S_0\) suffice.
\end{proof}

\newpage
\section*{Scope and evidence}\label{sec:scope}
\phantomsection
\addcontentsline{toc}{section}{Scope and evidence}
\markright{Scope and references}

\step{What remains open here}
The joint bound leaves the leading constant open for general
lists. Even for pairs, we do not know whether randomization attains
two or determinism attains three. Our proof of the lower bound of three
uses unannounced future releases and leaves the case of a fully
announced plan open. The exact ratio for an arbitrary fixed list
also remains open.

\step{Proof dependencies}
The upper bound builds on the queue and stack of~\cite{balance,esa}
and the effective class of~\cite{late}. The sharp upper bounds use
SRPT optimality~\cite{schrage}. The lower bounds use finite input
distributions or a deterministic construction. No claim relies on
numerical search.

\step{Lean proofs}
The companion Lean 4 project starts at \texttt{OFT.lean}.
The main entries are \texttt{OFT.T1} through \texttt{OFT.T4},
\texttt{OFT.T5\_small}, \texttt{OFT.T5\_equal},
\texttt{OFT.T5\_disjoint} and \texttt{OFT.T6}. The file
\texttt{Verify.lean} lists additional clauses. The development
includes the service model, causality across different job counts,
expectation on a fixed input, and a proof of SRPT optimality.
The accompanying verification record identifies the checked
sources, proof variants and trust assumptions.

\step{Disclosure}
A human contributor proposed the finite-list question, comparison
with sequential revelation, the two-entry case and the joint
parameter focus. OpenAI models working through Codex developed
the proofs, manuscript and formalization. Additional AI readers
checked the arguments and replayed the proofs. AI reviews can share
blind spots. No human proof review, peer review or priority is claimed.

\step{Reuse}
Chang Xu (LamKappa) maintains this release. The original paper,
figures, \LaTeX{} source and data are available under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The original Lean proofs and code use the
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.
The layout adapts the
\href{https://github.com/LamKappa/research-results/tree/f945319d20729eb1b305760db42f7fb8f3b7b0bc/results/steiner-forests/paper}{Steiner forests manuscript template, version 1}
under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The source records the attribution and changes.

\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection

\endgroup
\end{document}